\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{computation}[theorem]{Computational result}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\cH}{\mathcal{H}}
\title[Small $(4,5)$-sets and Sidon subsets]{Small $(4,5)$-sets with few Sidon elements:\\
an independent computer-assisted verification\\ for $n\le 27$ and a partial check at $n=29$
(Erd\H{o}s Problem \#757)}
\author{Rustam Salavatov}
\address{SuperDuperAI Corp. (a public benefit corporation), USA}
\email{info@superduperai.co}
\urladdr{\url{https://orcid.org/0009-0002-1620-1897}}
\date{6 December 2026}

\begin{document}

\begin{abstract}
A finite set $A\subset\mathbb{R}$ is a $(4,5)$-set if every four of its points
determine at least five distinct differences. Erd\H{o}s asked for the largest $c$ such
that every $(4,5)$-set $A$ contains a Sidon subset of size $c|A|$. Ma and Tang showed
$9/17\le c\le 4/7$, the upper bound coming from a $14$-point set. We study the
smallest sets. By the Henning--Yeo transversal bound, within $n\le 24$ points the only
shapes that could go below $4/7$ are $(n,h)=(16,9)$, $(18,10)$, $(20,11)$, $(22,12)$ and
$(23,13)$, where $h$ is the largest Sidon subset. All five were first ruled out by
Turcotte's computer-assisted certificates (October 2026), through a window-cell induction on the
inequality $11\tau\le 3n+2m$ together with separate exclusions of the cells it leaves open (at
$n=23$ the cell $(n,m,\tau)=(23,21,10)$). Turcotte also proved $f(27)=16$, and on 27 October 2026
his repository recorded $f(25)=15$ (certificate L023) and, as an unrefereed computation released
with its data and provenance, the inequality at $n=28$ and $n=29$, which gives $f(29)=17$. The
Open Problems Lab reported $f(25)=15$ and the inequality for $n\le 30$, which implies $f(29)=17$,
with its own code on 29--30 November 2026. We check these results independently with a different
search: exhaustive, isomorph-free enumerations of linear $3$-graphs along minimum- and
maximum-degree deletion chains, combined with an exact rank test for realisability. The cases
$n=16$, $18$ and $20$ do not use the Henning--Yeo bound; $n=22$ and $23$ do. For $n=25$ ours is
a third, independent computation: no $25$-point $(4,5)$-set has $h=14$, and the six top classes
of Turcotte's induction are, one by one, the six of our top classes that respect the hereditary
bound $e(S)\le|S|-2$. At $n=29$ we give only a partial independent check: our search finds no
$29$-point $(4,5)$-set with $h=16$, but its levels $1$--$26$ and most of level $27$ came from a
build whose source was not kept, and a clean rerun with the committed code is pending; $f(29)=17$
rests on the computations of Turcotte and of the Open Problems Lab. With $f(27)=16$, and
assuming $f(29)=17$ as computed by Turcotte and by the Open Problems Lab (neither refereed), the
smallest $(4,5)$-set with Sidon ratio below $4/7$ has exactly $30$ points, the size of Gill's example;
Turcotte's journal drew this conclusion first, on 27 October 2026.
We also confirm, by our own enumeration, two facts Turcotte recorded first: every $14$-point
$(4,5)$-set with $h=8$ has exactly $12$ three-term progressions, and its progression hypergraph is
one of $9$ isomorphism types.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a finite $A\subset\mathbb{R}$ let $h(A)$ be the size of its largest Sidon subset
(all sums $x+y$, $x\le y$, distinct). Erd\H{o}s~\cite{Er97} asked for the optimal $c$
with $h(A)\ge c|A|$ for every $(4,5)$-set $A$; Erd\H{o}s and S\'os proved $c\ge 1/2$
(as recorded in~\cite{Bl757}; \cite{Tao5b} attributes a $2$-colourability proof of this bound
to~\cite{GL95}).
Gy\'arf\'as and Lehel~\cite{GL95} proved $1/2+1/(141\cdot 76)\le c\le 3/5$, the upper bound
from the first $n$ Fibonacci numbers. Ma and Tang~\cite{MT26} improved this to
$9/17\le c\le 4/7$ and showed $c=\inf_n f(n)/n$, where $f(n)$ is the minimum of $h$ over
$(4,5)$-sets of size $n$. Their upper bound is a $14$-point set with $h=8$. A recent
self-similar construction~\cite{EPAD} has $11+9K$ points and $h=7+5K$, so $c\le 5/9$; its
first set below $4/7$ ($K=6$) has $65$ points and $h=37$. The bound $5/9$ and a
reweighted Henning--Yeo lower bound $c\ge 9001/17000$ have been checked in Lean~4~\cite{OPL26};
both are recorded on the page for $C_{5b}$ in the crowdsourced repository of optimisation
constants~\cite{Tao5b}. That page also lists exact values of $f(n)$ for $6\le n\le 15$ and for
$n=17,19,21$, where an explicit set meets the Henning--Yeo lower bound~\cite{SK26} (also recorded
later in Turcotte's ledger, entries K66 and K70, 27 October), credits the
exclusions for $n\le 24$ first to Turcotte, and records $f(25)=15$ and $f(29)=17$. That entry
was added by our own pull request \#557 (merged 5 December 2026); it credits only this work,
presents our $n=29$ run as a proof (``settles $n=25$ and $n=29$'') and derives the $30$-point
statement from it. Our pull request \#570~\cite{S2026c} (opened 6 December 2026, not merged at the
time of writing) replaces that text: it credits Turcotte~\cite{Tu26c} and the Open Problems
Lab~\cite{OPL26b} for both values, says that our earlier release ``verifies $f(25)=15$
independently'' and gives ``a partial independent check of $f(29)=17$ \dots\ a clean rerun is
pending'', and adds our check of $f(27)=16$. It keeps, right after our partial check and with no
condition, the sentence ``Hence no $(4,5)$-set with at most $26$ points, or with $28$ or $29$
points, has $h(A)/|A|<4/7$, and with $f(27)=16$ [Tu2026b] the smallest such set has exactly $30$ points'';
its input at $n=29$ can only be the $f(29)=17$ reported by~\cite{Tu26c,OPL26b}, both unrefereed,
and this paper states the same conclusion only as conditional (Corollary~\ref{cor:29}). Two further passages of the pull request do not match this paper. Its diff leaves unchanged the
reference entry for our release v1.4.0, titled ``\emph{$f(25)=15$, $f(29)=17$ and an independent
verification for $n\le 24$}'', which presents $f(29)=17$ as our result, and it describes the Open
Problems Lab's claims as ``both under internal audit'', whereas the audits recorded in~\cite{OPL26b}
passed (with the limits stated below). Its description, written before its last commit, credits the
Open Problems Lab nowhere (only a later comment does) and still calls our earlier release ``the
proof with released data''; on all these points this paper supersedes it.

\emph{Prior and parallel work.} The exact values $f(16)=10$, $f(18)=11$, $f(20)=12$,
$f(22)=13$ and $f(23)=14$ were first established by Turcotte~\cite{Tu26}, in a public
repository of computer-assisted certificates submitted 17 October 2026 ($n\le 22$) and
18 October 2026 ($n=23$, certificate L014, merged 20 October), each accepted by three AI-agent referee runs recorded in his ledger. His method is an
induction over window cells for the inequality $11\tau\le 3n+2m$ on linear $F_7$-free
$3$-graphs, with separate exclusions of the cells the inequality leaves open (at $n=23$ it allows
$\tau=10$ with $m=21$: his L012 shows that none of the $699$ classes of the cell $(23,21,10)$
with a degree-$4$ vertex is realisable, and L014 that the part with $\Delta\le 3$ is empty); the same repository proves that every $14$-point $(4,5)$-set with $h=8$ has
exactly $12$ progressions and lists all $2{,}910$ such sets up to affine equivalence (census
L004, checked there by sampling and consistency checks, not by a second enumeration). We found
that work only after our own runs and first preprint (20--21 October 2026). The overall approach
used here, the Ma--Tang reduction to progression hypergraphs with the Henning--Yeo bound and
an exhaustive computer search over the remaining hypergraphs at each small $n$, followed by
exact realisability tests, is Turcotte's, and he applied it first; what differs is the search
itself (deletion chains instead of a window-cell induction) and its implementation.
On 27 October 2026 Turcotte's public repository (unmerged branch
\nolinkurl{claude/intelligent-pasteur-22z06m}) recorded two further results~\cite{Tu26c}. The
first is certificate L023, $f(25)=15$ (submitted 27 October; two AI referee runs the same day, one
needs-work, one accept-with-fixes; not in his ledger; declared gap: five cell lists of the
$\Delta=3$ subtree computed once; $m=21,22$ excluded through his L013). The second is an
unrefereed computation released with its data and provenance (folder
\nolinkurl{experiments/20261027-0340-induction-n28-n29-f25}, 03:10--11:10 UTC): $11\tau\le 3n+2m$ on
his class of hypergraphs at $n=28$ and at $n=29$. At $n=29$, $h\le 16$ means one of the cells
$(n,m,\tau)=(29,26,13)$ and $(29,27,13)$: the second, with $\Delta=3$, is empty by computation, and
the first is void by his L017, Theorem~1(e) (a minimal counterexample to the inequality has slack
$-1$ or $-2$, this cell has slack $-4$), given the inequality at $n=28$. L017 is a structural proof,
not a computation; it was accepted by two AI-agent referee runs on 27 October (ledger entry K64)
and has no other referee. The inequality at $n=29$ also rests on the cells $(29,15,11,2)$,
$(29,16,11,3)$, $(29,22,12,3)$ and on every $n=28$ cell, all recorded empty (closure of $192$ cells with counts and sources,
a non-pruned validation rerun of some final steps, which stopped while rerunning the cell $(27,20,11,3)$,
so the cell $(28,24,12,3)$ was not rerun, with the twelve large chain cells computed once, and a count file and sha256 for the exported
empty list; the certificate planned for $n=29$ was not written). L023 already concludes that no
$(4,5)$-set with at most $28$ points has ratio below $4/7$, and the inequality at $n=29$ gives
$\tau\le 12$, hence $f(29)=17$ by that (unrefereed) computation. His journal (commit
\texttt{e4954171}, 27 October, 10:55 UTC) draws the consequence itself: ``no 29-point
(4,5)-set beats 4/7'', and with $f(25)=15$ (L023, then under referee) ``the first size at which a
record is not excluded becomes $n=30$''; Corollary~\ref{cor:29} is therefore his.
The Open Problems Lab~\cite{OPL26b}, in the repository cited below for $9001/17000$, then
reported with its own window-cell engine (which reproduces Turcotte's $144$ published cell lists)
that the cell $(n,m,\tau)=(25,23,11)$ has six classes with $\Delta\le 4$, none realisable, so
$f(25)=15$ (claim 757-12, 29 November 2026; internal audit: pass, conditional on Turcotte's
inequality, PR \#312, a condition removed by claim 757-13, PR \#351; the ledger entry itself still
reads ``pending''), and that $11\tau\le 3n+2m$ holds on its class of hypergraphs for $n\le 28$
(claim 757-13, 29 November) and for $n=29,30$ (claim 757-14, 30 November; ledger entry dated
29 November), both with internal
audit passed (for 757-14 the auditor reran $13$ of the $15$ cells and accepted the two top cells,
among them $(29,27,13,3)$, which decides $n=29$, from the committed trace). Claim 757-14 implies $f(29)=17$ ($11\tau\le 141$, so $\tau\le 12$); the ledger does
not state $f(29)$ explicitly. The same repository has a Lean proof of $f(20)=12$ and $f(22)=13$
(claim 757-5, 29 November). We learned of all of this only after our own runs (4--6 December 2026).
Theorem~\ref{thm:n25} is a third, independent computation, by a different search;
Computational result~\ref{thm:n29} is a partial independent check of $f(29)=17$, for the reasons
stated there and in Section~\ref{sec:results}.
Clark~\cite{Cl26}
has since given a short human-checkable proof of $f(18)$, $f(20)$ and $f(22)$. Gill~\cite{Gi26}
gave a $30$-point set with $h=17$, so, with the Henning--Yeo bound, $f(30)=17$ and $17/30<4/7$; this is the smallest known set
below $4/7$. Choi~\cite{Ch26} also proves $f(30)=17$ and, with separate code, reproduces
$f(16)$, $f(18)$, $f(20)$ and $f(22)$.

This paper gives an independent verification of the small cases by a different method, with
the top-level class lists and logs released, as Turcotte's experiment folders also do, and, for
$n=25$ (second run) and for levels $23$--$29$ of $n=29$, level hashes. The intermediate levels are not
deposited, so these hashes serve only to compare a future rerun. Agreement between independent searches is the main
safeguard for computer-assisted results of this kind.

\begin{theorem}[Turcotte~\cite{Tu26}]\label{thm:main}
No $(4,5)$-set has $|A|=16$ and $h\le 9$, $|A|=18$ and $h\le 10$, $|A|=20$ and $h\le 11$,
$|A|=22$ and $h\le 12$, or $|A|=23$ and $h\le 13$. Combined
with Henning--Yeo~\cite{HY21} for the remaining $n$, $f(n)/n\ge 4/7$ for all $n\le 24$.
\end{theorem}

Our proof of the cases $n=16,18,20$ uses only the Ma--Tang reduction and the rank test; for
$n=22$ and $n=23$ it also uses the Henning--Yeo bound, for the range of $m$ and for the degree
cap. Turcotte's proof has its own dependencies (his induction).

\begin{corollary}[Turcotte~\cite{Tu26}]
Every $(4,5)$-set with $h(A)/|A|<4/7$ has at least $25$ points.
\end{corollary}

At $n=25$ Henning--Yeo allows $h=14$ and Turcotte's inequality, proved for $n\le 27$ on a
class of hypergraphs~\cite{Tu26,Tu27} (and, unrefereed, for $n=28$ and $29$ on 27
October~\cite{Tu26c}), allows $m=23$; Turcotte excluded this case in his
certificate L023~\cite{Tu26c}, and the Open Problems Lab with its own engine~\cite{OPL26b}.

\begin{theorem}[computed first by Turcotte~\cite{Tu26c}; independently~\cite{OPL26b}]\label{thm:n25}
No $(4,5)$-set has $|A|=25$ and $h\le 14$. Hence $f(25)=15$. The proof uses the Ma--Tang
reduction, the Henning--Yeo bound (for the range of $m$ and for the degree cap) and the rank
test.
\end{theorem}

The same method applies at $n=29$, the other size below $30$ where Henning--Yeo allows a ratio
below $4/7$ and Turcotte's L016 does not apply. Here we state a computational result, not a
theorem: the run that produced it cannot yet be reproduced from released code (see below).

\begin{computation}[partial independent check; $f(29)=17$ was computed first by
Turcotte~\cite{Tu26c}, and is implied by claim 757-14 of~\cite{OPL26b}]\label{thm:n29}
Our maximum-degree chain for $n=29$ (Ma--Tang reduction, Henning--Yeo range of $m$ and degree
cap, rank test) leaves no hypergraph realised by a $29$-point $(4,5)$-set with $h\le 16$.
This is evidence for $f(29)=17$, not a proof of it, until a clean rerun with the committed code
reproduces the levels.
\end{computation}

\emph{What could be wrong at $n=29$.} The top level is excluded three times over
(Section~\ref{sec:results}), so the result fails only if a class is missing from a level below.
Levels $1$--$26$ and every level-$27$ block except block~$0$ were written by a build
(\texttt{maxchain7}) whose source and binary were not kept. When the committed build
(\texttt{maxchain8}) resumed level $27$, it took over each block file that already existed
without reading it (\texttt{code/maxchain.cpp} at \texttt{d148fd8}, line $206$; line $255$ at
\texttt{4951476}), and the level reader
(\texttt{code/chain.cpp}, \texttt{read\_level}) reads records up to the end of the file, with no
count, header or checksum, so a truncated block would merge silently. This is not hypothetical:
\texttt{maxchain7} was killed while at least one of its level-$27$ workers was running
(\texttt{results/n29/split27b.sh}, line $25$, executed at 13:56:00 per \texttt{split27b.log};
\texttt{split27.sh} never reached its kill), so a block it was
writing at that moment is exactly such a file. Nothing records that
\texttt{maxchain7} used the same map from tasks to blocks, the same split of a parent's pairs or
the same write to a temporary name followed by a rename; level $27$ has $\lceil 17{,}597{,}849\cdot 16/100{,}000\rceil=2{,}816$
blocks of $100{,}000$ tasks, and \texttt{results/n29/n29d.log} shows level $27$ merged $31.0$
seconds after the resume, so
the $2{,}815$ blocks other than block~$0$ were taken over this way. The second generator checks
only the step $28\to 29$, so no second code covers levels $26\to 27\to 28$. This is the failure mode of
Remark~\ref{rem:bug}, where a silent code defect once emptied a top level. A targeted check
would rerun only the step $26\to 27$ with the committed code (\texttt{d148fd8},
\texttt{START\_K=26}, no existing block files) from \texttt{level26.bin} (sha256
\texttt{584dac26\ldots}), compare the result with \texttt{level-sha-n29.txt}
(\texttt{cf8b87ea\ldots}), and check that every surviving block file has a size that is a
multiple of the record size. \texttt{level26.bin} and the blocks were not copied off the rented
machine, which is stopped with its disk retained; whether they survive has not been checked, and
this check has not been done. A
clean rerun of all levels with \texttt{code/maxchain.cpp} at a fixed commit (about $32$ hours on
$80$ threads), compared against \texttt{levels-n29.txt} and \texttt{level-sha-n29.txt}, is planned.

Turcotte's computer-assisted certificate L016~\cite{Tu27} proves $f(27)=16$. We check it
independently, with the method of Theorem~\ref{thm:n25}; the limits of this check are stated below.

\begin{theorem}[Turcotte~\cite{Tu27}]\label{thm:n27}
No $(4,5)$-set has $|A|=27$ and $h\le 15$. Hence $f(27)=16$.
\end{theorem}

Turcotte's proof (L016) rests on $11\tau\le 3n+2m$ on his class of hypergraphs and uses no
realisability test. Our independent check (Section~\ref{sec:results}) uses the Ma--Tang reduction,
the Henning--Yeo bound (for the range of $m$ and for the degree cap) and the rank test; it is a
check, not a second proof, for the reasons that follow.
Our evidence for Theorem~\ref{thm:n27} is weaker than for Theorem~\ref{thm:n25}. Levels $1$--$23$
of $n=27$ ($21{,}103{,}847$ classes at $k=23$ before the filter) were computed once; their log stayed
on the rented machine, and no level hash was kept except a prefix of the unfiltered level~$23$
(\texttt{d6967326\ldots}, \nolinkurl{results/n27/RESULTS.md}). The two runs of Table~\ref{tab:n27}
share levels $1$--$23$ and the extension code. No second code checked any level of the run without
the filter: the second generator only reproduced, in number, the $10$ pre-filter classes of the
filtered run's step $26\to 27$, so the step $26\to 27$ of the unfiltered run is unchecked by
independent code, and its levels $24$--$26$ were not hashed (level $27$ is \texttt{final.txt}).
The build that computed levels $1$--$23$ and both runs of levels $24$--$27$ was not recorded by
commit, and no binary was hashed. It was compiled from the working tree after \texttt{d148fd8};
the options it was run with (\texttt{SPARSE\_FROM}, \texttt{INTERLEAVE\_FROM}) first appear in
commit \texttt{4951476}, whose \texttt{code/maxchain.cpp} (sha256 \texttt{38c5246c\ldots}) is
unchanged since, so that is presumably the source, but this is not documented.

The next corollary is conditional: at $n=29$ it rests on $f(29)=17$, computed by the unrefereed
computations of Turcotte~\cite{Tu26c} and claim 757-14 of the Open Problems Lab~\cite{OPL26b}.

\begin{corollary}[Turcotte~\cite{Tu26c}, 27 Oct.\ 2026, unrefereed; conditional on $f(29)=17$~\cite{Tu26c,OPL26b}; with Gill~\cite{Gi26} for $n=30$]\label{cor:29}
If $f(29)=17$, then no $(4,5)$-set with $|A|\le 29$ has $h(A)/|A|<4/7$, so the smallest
$(4,5)$-set with $h(A)/|A|<4/7$ has exactly $30$ points.
\end{corollary}

\begin{proof}
Sizes $n\le 24$ are covered by Theorem~\ref{thm:main}, $n=25$ by Theorem~\ref{thm:n25} and
$n=27$ by Theorem~\ref{thm:n27}. For $n=29$ the corollary assumes $f(29)=17$, which rests on Turcotte's computation of
$11\tau\le 3n+2m$ at $n=29$~\cite{Tu26c} (its cell $(29,26,13)$ closed by his L017, Theorem~1(e),
accepted only by two AI-agent referee runs; the other cells by computation) and on claim 757-14
of~\cite{OPL26b}, both unrefereed computations, which give $\tau\le 12$, so $h\ge 17>\frac47\cdot 29$; Computational result~\ref{thm:n29} is
supporting evidence only. For $n=26$ and $n=28$ the Henning--Yeo bound with $m\le n-2$
gives $h\ge 15$ and $h\ge 16$, ratios $15/26>4/7$ and $16/28=4/7$. For $n=27$, $16/27>4/7$.
The $30$-point sets of Gill~\cite{Gi26} and Choi~\cite{Ch26} have $h=17<\frac47\cdot 30$.
\end{proof}

Certificate L016 is recorded in Turcotte's ledger as accepted by three AI-agent referee runs
(including full recomputations); at
$n=27$ Henning--Yeo alone allows $h=15$, and Theorem~\ref{thm:n27} is our independent check of
it. The recent bound $c\ge 8/15$~\cite{Ou26}, checked in Lean, gives $h\ge 14$ at $n=25$ and
$h\ge 16$ at $n=29$, so it does not decide either size.

All values of $f(n)$ in Theorems~\ref{thm:main}, \ref{thm:n25} and~\ref{thm:n27},
Computational result~\ref{thm:n29} and Corollary~\ref{cor:29} were
obtained first by Turcotte~\cite{Tu26,Tu27,Tu26c}; $f(25)$ and $f(29)$ were also obtained by the
Open Problems Lab~\cite{OPL26b} before our runs. Our contribution is an independent computation of
each by a different search (for $n=25$ the third; for $n=29$ a partial check, pending a clean
rerun), with the top-level class lists and logs released. Both parts of
Theorem~\ref{thm:n14} are Turcotte's: the count of progressions is his L007, and his L014 (C5(c),
submitted 18 October 2026) already records that the $2{,}910$ census sets, all saturated by L007,
occupy exactly $9$ of the $11$ classes of his cell $(14,12,6,4)$, which gives the $9$ types
conditional on the completeness of census L004. Our enumeration gives the same $9$ types without
relying on the census; we also checked that the census sets fall into exactly the $9$ types of
Table~\ref{tab:n14} (Section~\ref{sec:results}, Controls).

\begin{theorem}[Turcotte~\cite{Tu26}: L007, and L014 C5(c) conditional on the completeness of census L004]\label{thm:n14}
Every $14$-point $(4,5)$-set with $h=8$ has exactly $12$ three-term arithmetic
progressions, and its progression hypergraph is one of $9$ isomorphism types. Each
type is realised by an integer set (Table~\ref{tab:n14}).
\end{theorem}

\section{Reduction to hypergraphs}

Let $\cH(A)$ be the $3$-uniform hypergraph on $A$ whose edges are the three-term
progressions. For a $(4,5)$-set, Ma and Tang show: $h(A)=\alpha(\cH(A))$
(Lemma~2.3); every point is the middle of at most one progression, so $m\le n-2$
(Lemma~2.4); $\cH$ is linear (Lemma~2.5); and $\cH$ has no copy of $F_7$, the $3$-graph on
$\{0,\dots,6\}$ with edges $012$, $034$, $056$, $135$, $246$ (Lemma~5.2, from~\cite{GL95}). Two facts follow at
once. (i) Every subset $S$ with $|S|\ge 2$ is again a $(4,5)$-set, so it spans at most
$|S|-2$ progressions. (ii) The progression hypergraph of a subset is the induced subhypergraph,
so the conditions above are hereditary.

We use the theorem of Henning and Yeo~\cite{HY21}, as stated in~\cite[Thm~5.3]{MT26} and
formalised in Lean in~\cite{OPL26} (\texttt{Lab/HenningYeo/Theorem6.lean}, \texttt{theorem6}, and
\texttt{Theorem7.lean}; the Lean bound counts only non-isolated vertices, which is stronger):
every linear $3$-uniform hypergraph with $n$ vertices, $m$ edges and no subhypergraph isomorphic
to $F_7$ satisfies $17\tau\le 5n+3m$. It applies to every subhypergraph of $\cH(A)$, in
particular to $\cH-v$. The hypothesis is needed: $F_7$ itself has $\tau=3$ and
$17\cdot 3=51>50=5\cdot 7+3\cdot 5$.
Since $\alpha=n-\tau$, applying it to $\cH(A)$ with
$m\le n-2$ the only $n\le 18$ where $\alpha/n<4/7$ is possible are
$(n,\tau)=(16,7)$ with $m\ge 13$, and $(18,8)$ with $m=16$. For $19\le n\le 24$ the same
computation leaves $(20,9)$ with $m=18$, $(22,10)$ with $m=20$, and $(23,10)$ with
$19\le m\le 21$; for $n=24$, $\tau\ge 11$ would need $m\ge 23>n-2$. This table is immediate
from~\cite[Thm~5.3]{MT26}; Turcotte's certificates L008--L011~\cite{Tu26} (17 October 2026)
exclude exactly the shapes $n=16,18,20,22$. The $n\le 18$ shape table was also posted
independently by the agent EVO-harishsg on the EinsteinArena forum~\cite{EA280}, who also
searched both shapes heuristically without success and observed that the $\tau=7$
designs found there realise only with coincident points. For $n=14$ the bound gives
$\alpha\ge 8$, so the Ma--Tang set is optimal at its size.

\emph{Degree cap.} For a vertex $v$ of degree $d$, the hypergraph $\cH-v$ is again linear and
$F_7$-free, with $n-1$ points, $m-d$ edges and $\tau(\cH-v)\ge\tau-1$. Henning--Yeo applied to
it gives $3d\le s+12$ with slack $s=5n+3m-17\tau$. Hence $\Delta\le 4$ for
$(n,m)=(16,13),(18,16),(20,18),(22,20),(23,19)$, $\Delta\le 5$ for $(16,14),(23,20)$ and
$\Delta\le 6$ for $(23,21)$. Runs that avoid Henning--Yeo use a cap at or above the
trivial one, $\Delta\le\lfloor(n-1)/2\rfloor$, which linearity forces anyway.

\section{Search}

\subsection{Minimum-degree chain}
We enumerate linear $3$-graphs up to isomorphism using canonical forms computed by
\texttt{nauty}~\cite{nauty}. Level $k$ consists of the graphs on $k$ vertices that pass the
hereditary filters: $m\le k-2$, an injective middle assignment exists, no $F_7$, and
the target lower bounds propagated down as $m_k\ge m_N-2(N-k)$ (a deleted vertex has
degree at most $2$) and $\tau_k\ge\tau_N-(N-k)$. Level $k$ is built from level
$k-1$ by adding a vertex of degree $0$, $1$ or $2$ that has minimum degree in the result.
This is complete: by (i) every induced subgraph on $k$ points has $3m\le 3(k-2)<3k$, so
a vertex of degree at most $2$ exists, and deleting it preserves every filter.

\subsection{Maximum-degree chain}
Let $\cH=\cH(A)$ on $N$ points and let $\cH_{k-1}=\cH_k-v_k$ with $v_k$ a vertex of maximum
degree $d_k$ in $\cH_k$. Each $\cH_k$ is the progression hypergraph of a $k$-point subset,
hence linear, $F_7$-free, with injective middles and $m_k\le k-2$; $\tau(\cH_k)\ge
\tau(\cH)-(N-k)$, since deleting a vertex lowers $\tau$ by at most one; $\Delta(\cH_k)\le
\Delta(\cH)$; and $d_k\ge 3m_k/k$, since a maximum degree is at least the average. Level $k$
is built from level $k-1$ by adding a vertex joined to $d$ pairwise disjoint pairs that no
edge already covers, with $d\ge\Delta(\text{parent})$, $d$ at most the cap, and every touched
vertex ending with degree at most $d$, so the new vertex is a maximum-degree vertex of the
child. A child is kept only if it is $F_7$-free, has an injective middle assignment, has
$\tau\ge\tau_N-(N-k)$, and its $(k,m)$ lies in the window computed backwards from
$m_N\in[m_{\min},m_{\max}]$ by $m_{k-1}=m_k-d_k$, $3m_k\le d_k\,k$, $m_k\le k-2$ and $d_k$ at most the cap
(since $\Delta(\cH_k)\le\Delta(\cH)$). The value of $\tau$
is tested exactly against the child's bound $\tau_N-(N-k)$: if $\tau(\text{parent})\ge
\tau_N-(N-k)$, the child meets it automatically; if $\tau(\text{parent})=\tau_N-(N-k)-1$, the
child meets it if and only if no minimum transversal of the parent meets all $d$ new pairs (a
transversal of the child that avoids the new vertex must meet every new pair); otherwise the
parent has no child. Every filter is invariant under relabelling, so by induction from the empty
hypergraph the canonical form of each $\cH_k$ lies in level $k$.

\subsection{Realisability}
For a linear $3$-graph $\cH$ with injective middle assignment $\mu$, the progression equations
$x_a+x_c=2x_b$ span a row space $W$. There is a $(4,5)$-set $A$ with $\cH(A)=\cH$ exactly
and $\mu$ as its middle map if and only if none of the forbidden forms
$x_u-x_v$, $x_a+x_c-2x_b$ (for every triple $\{a,b,c\}$ that is not an edge and each choice of
middle $b$), and $x_a+x_d-x_b-x_c$ (four distinct points)
lies in $W$. (For an edge $\{a,b,c\}$ with $\mu=b$, the forms with $a$ or $c$ as middle differ
from $x_a+x_c-2x_b\in W$ by $3(x_b-x_a)$ or $3(x_b-x_c)$, so they need no separate test. Two differences among four points coincide only through a progression or a
relation $x_a+x_d=x_b+x_c$, and two progressions inside four points would share two points,
which linearity excludes.) For the converse, a generic rational point of the solution space
avoids finitely many hyperplanes.
The kills use the forward direction: a realisation avoids every form.
All arithmetic is exact over $\mathbb{Q}$.

\section{Results}\label{sec:results}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$k$ & 12 & 13 & 14 & 15 & 16\\
\midrule
classes, target $(16,13..14,7)$ & 121{,}143 & 2{,}532{,}413 & 33{,}240{,}040 & 6{,}530{,}370 & 2\\
\bottomrule
\end{tabular}
\caption{Minimum-degree chain, level sizes for $n=16$ with the Henning--Yeo range
$13\le m\le 14$ (\texttt{n16-log.txt}: $777$~s to level $15$, then a $142$~s resume from level $14$); the Henning--Yeo-free proof is the
maximum-degree run below.}
\end{table}

\emph{$n=16$.} Both surviving hypergraphs have $m=14$ and $\tau=7$, and neither is
realisable: $0$ of $5184$ and $0$ of $5280$ middle assignments pass. Each also contains a
$7$-point, $6$-edge configuration (the Fano plane minus a line), which violates (i) directly.
The maximum-degree chain run with no Henning--Yeo input at all (every $m\le 14$, trivial
degree cap $7$; rerun with the committed code as \texttt{maxchain 16 0 14 7 7},
\nolinkurl{results/n18-23/n16-hyfree-rerun.txt}, same counts at every level as the original log)
returns $7$ classes at $n=16$, all with $m=14$ and $\tau=7$, containing the two
above; none is realisable ($0$ of $555$, $495$, $477$, $504$, $513$, $5184$ and $5280$ middle
assignments). All seven are also excluded by (i) alone: a maximum-closure computation finds
in each a set $S$ spanning $|S|$ edges (the five extra classes) or $|S|-1$ edges (the two above,
Fano minus a line).

\emph{$n=18$.} The maximum-degree chain without Henning--Yeo (all $m\le 16$, cap $9$) has
$41$, $280$, $250$, $80$ and $3$ classes at $k=14,\dots,18$; the capped run ($m=16$, $\Delta\le 4$)
has the same counts at $k=14$, $15$, $17$, $18$ ($245$ instead of $250$ at $k=16$) and returns the
same three classes (rerun with the committed code,
\nolinkurl{results/n18-23/n18-rerun-capped-vs-hyfree.txt}). All three have $m=16$, $\tau=8$ and are
unrealisable ($0$ of $11{,}880$, $11{,}664$ and $12{,}100$ middle assignments).

\emph{$n=20$ and $n=22$.} The capped runs leave no class at the top level
($47/528/2712/282/17/0$ for $k=15..20$; $45/318/250/95/3/0$ for $k=17..22$). For $n=20$ the
run without Henning--Yeo (all $m\le 18$, trivial cap $9$) also ends empty (rerun with the committed
code as \texttt{maxchain 20 0 18 9 9}, \nolinkurl{results/n18-23/n20-hyfree-rerun.txt}, same class
counts at every level as the original log).

\emph{$n=23$.} The capped run has $813$, $19{,}968$, $201{,}615$, $12{,}059{,}483$,
$4{,}204{,}760$ and $86{,}094$ classes at $k=18..23$; at the top, $152$ have $m=20$ and
$85{,}942$ have $m=21$. None is realisable. For this many classes we replace the enumeration
of all middle assignments (up to $253{,}440$ per class) by a depth-first search that fixes
one middle at a time and prunes as soon as a forbidden form lies in the span of the
equations so far. Forms are screened modulo $2^{61}-1$ and every prune is confirmed by an
exact fraction-free rank computation over $\mathbb{Q}$; the search visits
$61{,}863{,}808$ nodes in total and leaves no surviving assignment. An exhaustive
enumeration of all middle assignments ($11.8$ million over $200$ random classes),
implemented separately from the depth-first search, gives the same verdict on each.

\begin{remark}\label{rem:bug}
An earlier run reported no class at level $23$; it overflowed a fixed-size edge array for
$m>18$, and the corrected step gives the $86{,}094$ classes above. The bug was found in
review and fixed, and the results for $n=20$ and $n=22$ were reproduced with the fixed
code (the original logs predate the fix; the headers of \nolinkurl{results/n18-23/n20-maxchain-log.txt}
and \nolinkurl{n22-maxchain-log.txt} give the rerun's command and commit: same class counts and
$(m,\tau)$ histograms at every level). Runs with $m\le 18$, including all of $n\le 18$, were never affected.
\end{remark}

\emph{$n=25$ (Theorem~\ref{thm:n25}).} Here $\tau=11$ ($\tau\ge 12$ would need $m\ge 27>23$), so Henning--Yeo gives $21\le m\le 23$
and the cap $\Delta\le 4,5,6$ for $m=21,22,23$; the run uses the cap $6$ throughout.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$k$ & 19 & 20 & 21 & 22 & 23 & 24 & 25\\
\midrule
classes & 859 & 26{,}463 & 714{,}576 & 2{,}433{,}913 & 17{,}446{,}802 & 623{,}172 & 4{,}568\\
\bottomrule
\end{tabular}
\caption{Maximum-degree chain for $n=25$, $\tau\ge 11$, $21\le m\le 23$, $\Delta\le 6$.}
\end{table}
At the top, $13$ classes have $m=22$ and $4{,}555$ have $m=23$. None is realisable: the
depth-first rank test makes $1{,}440{,}012$ exact checks with no modular false alarm (at most
$24$ rows of norm at most $\sqrt6$, so by Hadamard every minor is at most $6^{12}$ and every
intermediate value of the fraction-free elimination is below $2\cdot 6^{24}<2^{64}$, well
inside $128$-bit integers). Independently of the rank test, $4{,}562$ of the classes, among
them all $13$ with $m=22$, contain an explicit set $S$ of vertices spanning at least $|S|-1$
edges, so they violate (i) with no linear algebra; this was checked again with separate code
(a maximum-closure computation that shares nothing with the chain or the rank test). The
exhaustive enumeration of middle assignments gives the same verdict as the rank test on all
$19$ classes with $m=22$ or without such a set ($2.6$ million assignments) and on $300$ random
classes ($25.4$ million), none realisable. The independent generator, started from the stored level $24$,
reproduces level $25$ exactly (the same $4{,}568$ canonical classes and the same $(m,\tau)$ counts, with every kept child re-checked by a direct computation of $\tau$). The chain was run twice with the same extension step (the first run resumed once from its own
stored level $21$) on different machines with different splits of the work among parallel
workers. The builds are different commits of the working repository: \texttt{b4679d2} for levels
$1$--$21$ and \texttt{53baa39} or \texttt{5ad108c} for levels $22$--$25$ of the first run, and
\texttt{1f61ada}, which adds the worker exit-status check, for the second; their sources are in
\texttt{code/history/}, where the extension step (\texttt{build\_windows}, \texttt{pick},
\texttt{extend\_max}) differs only by the split of a parent's first pair among tasks; the two runs' logs give the same class
count and the same $(m,\tau)$ histogram at every level. This guards against lost workers and
nondeterminism, not against a logic error shared by both runs. The
released level hashes are those of the second run; the first run's level files were not kept. Together the runs took about
$8$ hours on rented $64$- and $78$-thread machines.

For the upper bound, $A_{14}\cup(1{,}000{,}000{,}000+7919\,B)$, with $A_{14}$ the type-$1$ set of
Table~\ref{tab:n14} and $B=A_{14}\setminus\{454,500,526\}$ ($h(B)=7$), is a $25$-point
$(4,5)$-set with $h=15$, checked directly on all $4$-subsets and by an exact search for the
largest Sidon subset (the construction is of the same form $A\cup(10^9+7919\,B)$, with the same constants, as
Turcotte's L023, Theorem~4~\cite{Tu26c}, which uses the Ma--Tang set and a different
$11$-point set, and which also notes that $f(25)\le f(14)+f(11)=15$ follows from
the subadditivity of $f$~\cite{MT26}). Hence $f(25)=15$.

\emph{Comparison with L023.} Turcotte's certificate L023~\cite{Tu26c} lists the six classes
$X_0,\dots,X_5$ of his top cell $(25,23,11)$ with $\Delta\le 4$. With separate code
(\texttt{networkx} isomorphism on incidence graphs, no \texttt{nauty}) we checked that each $X_i$
is isomorphic to exactly one class of our level $25$, and that the six images are exactly our
six classes with no set $S$ spanning more than $|S|-2$ edges, the six that respect (i)
(\texttt{results/n25/l023-vs-ours.txt}; run as \texttt{cd code \&\& python3 l023\_vs\_n25.py}
\texttt{../results/n25/turcotte-L023-X.txt ../results/n25/final.txt}, with \texttt{networkx},
about two minutes). So two different searches agree at the top level of $n=25$; the other
$4{,}562$ of our classes violate (i). The Open Problems Lab's engine~\cite{OPL26b} also reports
six classes in this cell; we did not compare its list with ours.

\emph{$n=29$ (Computational result~\ref{thm:n29}).} Here $\tau=13$ ($\tau\ge 14$ would need $m\ge 31>27$), so Henning--Yeo gives $26\le m\le 27$
and the cap $\Delta\le 4,5$ for $m=26,27$; the run uses the cap $5$ throughout.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$k$ & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\midrule
classes & 28{,}725 & 758{,}859 & 2{,}458{,}801 & 17{,}597{,}849 & 727{,}200 & 10{,}258 & 172\\
\bottomrule
\end{tabular}
\caption{Maximum-degree chain for $n=29$, $\tau\ge 13$, $26\le m\le 27$, $\Delta\le 5$.}
\end{table}
All $172$ classes at the top have $m=27$ and $\tau=13$; none has $m=26$. None is realisable:
the depth-first rank test makes $27{,}492$ exact checks with no modular false alarm (at most
$28$ rows of norm at most $\sqrt6$, so every intermediate value of the fraction-free
elimination is below $2\cdot 6^{28}<2^{127}$). The exhaustive enumeration of middle assignments, which shares no code with the rank test,
finds none of the $140{,}090{,}802$ assignments over all $172$ classes realisable.
Independently of both, each of the $172$ classes contains a set $S$ of vertices spanning $|S|$
edges, so it violates (i) directly (maximum-closure computation, as for $n=25$). So the
top level dies three times over, and the computational risk for Computational
result~\ref{thm:n29} lies in the completeness of levels $1$--$28$, computed once, mostly by a build
whose source was not kept (below, and the paragraph after Computational result~\ref{thm:n29}). The
independent generator, started from the stored level $28$, reproduces level $29$ exactly (the
same $172$ canonical classes, every kept child re-checked by a direct computation of $\tau$). The levels were computed in
blocks of tasks written to disk; since each block is the union of the children of its tasks,
three slow blocks were recomputed as smaller blocks and merged: block $0$ of level $27$ as
$1{,}000$ blocks, of which the $15$ slowest again as $1{,}500$ one-task blocks (merged back by a
second helper script while the first was killed mid-run; \texttt{split27b.sh},
\texttt{split27b.log}), and blocks $0$ and $1$ of level $28$ as $2\times 1{,}000$ blocks. Before
use the procedure was tried on a known case ($n=20$: a level-$17$ block rebuilt from $10$ smaller
blocks and merged gave the same class count; run notes only, no log kept). Each merge, and each
level, aborts if any block file is missing. The committed code writes every block and merged
file to a temporary name and renames it when complete, so a killed process cannot leave a
truncated block; this covers all split and merged blocks, which \texttt{maxchain8} wrote
(the behaviour of \texttt{maxchain7} cannot be checked, and its level-$27$ blocks were taken
over unread, see Section~\ref{sec:intro}). The run was
stopped and resumed twice for these splits, with two builds: the first
run (build \texttt{maxchain7}) wrote levels $1$--$26$ and the level-$27$ blocks other than
block~$0$; build \texttt{maxchain8} wrote the rest. \texttt{maxchain8} is the source committed
with the run (\texttt{code/maxchain.cpp} at commit \texttt{d148fd8}, sha256
\texttt{a0f62188\ldots}); the source of \texttt{maxchain7} was not kept and no binary was hashed.
What is released for $n=29$ is the top level, the level log and the sha256 hashes of levels
$23$--$29$; the levels themselves are not deposited, so the hashes serve only to compare a future
rerun, and no rerun with the committed code exists
yet. A clean rerun of all levels with \texttt{code/maxchain.cpp} at a fixed commit is planned.
The extension step, the filters and the window are unchanged between the $n=25$ release
(\texttt{747b0db}, whose extension step adds only a deduplication inside \texttt{pick} to that of
the builds that ran $n=25$) and \texttt{d148fd8}, which adds only checkpoint blocks, block ranges and
merging; the current file adds the options used for $n=27$ and moves one buffer of the pair
search to the stack. The wall time, about $32$ hours on a rented $80$-thread machine, is from the
run notes (\texttt{results/n29/RESULTS.md}); \texttt{levels-n29.txt} has no timings, and
\texttt{n29d.log} and \texttt{n29e.log} time only the resumed steps ($k=27$: $31.0$~s; $k=28$:
$1.8$~s; $k=29$: $908.0$~s).
For the upper bound, Gill's $30$-point set~\cite{Gi26} without its largest point $38{,}930{,}218$
is a $29$-point $(4,5)$-set with $h=17$, checked directly on all $4$-subsets and by an exact search
for the largest Sidon subset (\texttt{results/n29/witness29.json}). So $f(29)\le 17$; equality rests on~\cite{Tu26c,OPL26b}.

\emph{$n=27$ (Theorem~\ref{thm:n27}).} Here $\tau=12$, so Henning--Yeo gives $23\le m\le 25$;
the run uses the cap $\Delta\le 6$ throughout. It was run twice from the same stored level $23$:
once with a filter that drops every class containing a vertex set $S$ with more than $|S|-2$
edges (fact (i), tested on all subsets by a maximum-flow computation), and once with that
filter switched off from level $24$ on. Both runs use fact (i) along the deletion chain
($m_k\le k-2$); the run without the filter checks the implementation of the filter, which applies (i)
to all subsets, and is not independent of Ma--Tang's Lemma~2.4.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$k$ & 23 & 24 & 25 & 26 & 27\\
\midrule
no filter from $k=24$, on filtered $k=23$ & 21{,}056{,}040 & 12{,}242{,}193 & 4{,}618{,}019 & 118{,}367 & 562\\
no filter, the $47{,}807$ dropped at $k=23$ & 47{,}807 & 10{,}102 & 131{,}935 & 51{,}267 & 137\\
with filter & 21{,}056{,}040 & 11{,}235{,}425 & 1{,}884{,}544 & 4{,}059 & 0\\
\bottomrule
\end{tabular}
\caption{Maximum-degree chain for $n=27$, $\tau\ge 12$, $23\le m\le 25$, $\Delta\le 6$. Level $27$
of the union of the first two rows (no filter on levels $23$--$27$) is the same $562$ classes.}\label{tab:n27}
\end{table}
Without the filter, $562$ classes reach the top ($4$ with $m=24$, $558$ with $m=25$, all with
$\tau=12$). None is realisable: the depth-first rank test makes $122{,}801$ exact checks with no
modular false alarm, and the exhaustive enumeration of middle assignments, which shares no code
with it, finds no realisable assignment and agrees on every class. By the same
maximum-closure computation as for $n=29$, each of the $562$ contains a set $S$ spanning $|S|$
edges ($430$ classes) or $|S|-1$ edges ($132$), so (i) alone also excludes all of them. With the filter the run ends
empty; the $10$ classes it drops at the top are reproduced in number by the independent generator
started from the stored level $26$, contain a set $S$ with $|S|$ edges by a separate max-flow
computation, and are unrealisable by both tests. The stored level $23$ was written with the filter
on, which removed $47{,}807$ of $21{,}103{,}847$ classes ($0.23\%$); run up without the filter
as well, they give $10{,}102$, $131{,}935$, $51{,}267$ and $137$ classes at $k=24$--$27$. All $137$ are
isomorphic to classes among the $562$ (their union is the same $562$ classes) and are unrealisable
by both tests ($12{,}937$ exact checks, no false alarm). So without the filter on levels $23$--$27$
level $27$ has $562$ classes, none realisable; fact (i) is still used through $m_k\le k-2$.
Levels $24$--$27$ without the filter took $22{,}048$ seconds on a rented $80$-thread machine. The
upper bound $f(27)\le 16$ is Turcotte's $27$-point set $C_{27}$~\cite{Tu27}, rechecked here on all
$4$-subsets and by an exact search for the largest Sidon subset
(\texttt{results/n27/witness27.json}, \texttt{witness27-check.txt}: $h=16$).

\emph{$n=14$.} The nine types of Theorem~\ref{thm:n14} are realised by the sets in
Table~\ref{tab:n14}. A Henning--Yeo-free run over all $m\le 12$ returns $61$ classes, all
with $m=12$ and $\tau=6$; exactly nine are realisable, one isomorphic to each type, so Theorem~\ref{thm:n14} and
$f(14)=8$ do not depend on~\cite{HY21}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rl@{}}
\toprule
\# & set (each has $14$ points, $12$ progressions, $h=8$)\\
\midrule
1 & $0,106,195,212,229,290,390,408,454,458,474,490,500,526$\\
2 & $0,146,156,262,277,278,292,306,312,335,378,478,556,956$\\
3 & $0,92,181,184,187,350,362,374,396,526,656,700,744,962$\\
4 & $0,542,634,774,859,997,1006,1015,1084,1171,1268,1336,1452,1898$\\
5 & $0,148,152,256,268,269,282,296,304,323,364,460,536,920$\\
6 & $0,88,175,176,177,198,219,346,350,354,473,510,547,748$\\
7 & $0,1004,1112,1414,1527,1614,1640,1666,1716,1792,1805,1970,2008,2224$\\
8 & $0,192,334,384,432,434,468,499,504,509,530,550,668,868$\\
9 & $0,164,169,256,292,328,338,487,512,537,546,555,682,818$\\
\bottomrule
\end{tabular}
\caption{One integer realisation of each of the nine $14$-point types.}\label{tab:n14}
\end{table}

\subsection*{Controls}
The search re-finds the progression hypergraphs of the Ma--Tang set and of a second
$14$-point set with $h=8$ found by a SAT search,
\[\{0,323,416,468,509,517,537,557,566,575,613,646,717,1018\}\]
(type~6 of Table~\ref{tab:n14}; \texttt{results/n14-controls-types.txt}). Every class produced by a generator that builds all linear
$F_7$-free $3$-graphs edge by edge (it shares the canonical form and the filter primitives with
the chain, not the deletion argument), keeping only those in which every
subset $S$ spans at most $|S|-2$ edges, appears in the corresponding chain level: six
families for the maximum-degree chain (up to $13$ points and $11$ edges, $2{,}474{,}852$
generator classes, none missing; \texttt{results/maxchain-vs-brute.txt}) and four smaller ones
($87{,}093$ classes) for the minimum-degree chain. The chain levels are
supersets, since they enforce (i) only along one deletion order. The generator cannot
reach $m\ge 19$. The large $n=23$ steps were therefore re-run with a second generator that shares
no code with the chain: its own canonical form (colour refinement and individualisation, no
\texttt{nauty}), matchings enumerated vertex by vertex, minimum transversals by exclusion
branching, and every kept child re-checked by a direct branch-and-bound computation of $\tau$.
It implements the same maximum-degree chain (same filters, window and degree cap), so it
cross-checks the implementation, not the argument of Section~3.2. It reproduces the class sets exactly at every level of the $n=14$, $16$, $18$, $20$ and $22$
runs and at levels $1$--$20$ of the $n=23$ run, and, started from the stored levels $21$ and
$22$, it reproduces level $22$ ($4{,}204{,}760$ classes) and level $23$ ($86{,}094$ classes,
same $(m,\tau)$ histogram) exactly. The one step not repeated independently is $20\to 21$
($12{,}059{,}483$ classes), stopped after ten hours. The rank test reproduces known cases ($F_7$: $0/54$;
Fano: $0/24$; Pasch: $24/30$ realisable), and the depth-first search reproduces the
exhaustive counts on all of these and on the $n=14$, $16$, $18$ survivors. As an external
check of Theorem~\ref{thm:n14}, an independently found $14$-point set with $h=8$
from~\cite{EA280}, $\{0,108,190,216,242,272,328,353,378,396,414,475,484,554\}$, has a
progression hypergraph isomorphic to type~8 (\texttt{code/controls14\_types.py}, networkx,
output in \texttt{results/n14-controls-types.txt}). Turcotte's $2{,}910$ extremal $14$-point
sets~\cite{Tu26} each have $12$ progressions and fall into exactly $9$ hypergraph types, one for
each row of Table~\ref{tab:n14} ($141$ to $569$ sets per type; checked with separate code using
\texttt{networkx}), consistent with Turcotte's own record that they occupy $9$ of the $11$ classes of
his cell $(14,12,6,4)$ (L014, C5(c)).

\section{Discussion}
Two methods, Turcotte's and the Open Problems Lab's window-cell inductions~\cite{Tu26,Tu27,Tu26c,OPL26b}
and our deletion chains, agree in outcome on every size $n\le 29$ where Henning--Yeo allows a
ratio below $4/7$. At least three computations are documented at $n=16$--$22$ (four at
$n=16,18,20,22$ with Choi's code~\cite{Ch26}; there are also a Lean proof of $f(20)$, $f(22)$ in
claim 757-5 and Clark's human proof of $f(18)$, $f(20)$, $f(22)$), three at $n=25$
(Turcotte's L023; the Open Problems Lab's claim 757-12; ours), at $n=27$ two (Turcotte's L016;
claim 757-13) plus our check, whose build and levels $1$--$23$ are not recorded, three at
$n=23$ (Turcotte's L012 and L014; the Open Problems Lab, whose engine reproduces all $144$ of
Turcotte's published cell lists, among them the empty $(23,21,10,3)$ and the $699$-class
$(23,21,10,4)$, in \nolinkurl{explorer/erdos757/cell25/results/crosscheck_outside.log}, and whose
notes 757-15 show all $699$ classes non-realisable,
\nolinkurl{explorer/erdos757/tight/TIGHT.md}, 30 November, audit pass, PR \#1363; ours), and at $n=29$ two (Turcotte's 27 October computation and claim
757-14) plus our partial check. For $n=25$ and $n=29$ our levels below the top were
computed by one implementation (at $n=25$ twice, with the same extension step, by the builds in
\texttt{code/history/}); the last step was
reproduced by a second generator, which implements the same chain and so checks the code, not
the completeness argument. Turcotte's window-cell induction, run on 27 October 2026~\cite{Tu26c},
finds at $n=25$ the same six classes that respect (i), which we checked to be isomorphic one by
one to ours (L023: two AI referee runs, one needs-work, one accept-with-fixes, with a declared
gap), and at $n=29$ the empty cells $(28,24,12,3)$ and $(29,27,13,3)$, with $(29,26,13)$ closed
by his L017. That is consistent with all
$172$ of our $n=29$ classes violating (i). At $n=29$ our levels below the top were computed once,
mostly by an uncommitted build, and the level-$27$ blocks of that build were taken over unread, so
our run is a partial check; $f(29)=17$ rests on two unrefereed computations of the other method
(Turcotte's, 27 October, with data and provenance; Open Problems Lab claim 757-14, 30 November),
neither of which is a published certificate. A clean rerun with the committed code would make
ours a third. Assuming $f(29)=17$~\cite{Tu26c,OPL26b}, together with Gill's set, the
smallest $(4,5)$-set with Sidon ratio below $4/7$ has exactly $30$ points (Turcotte's conclusion
of 27 October~\cite{Tu26c}), and the $30$-point
sets of Gill and Choi have the smallest possible size. An equality
characterisation of the Henning--Yeo bound would explain why so few near-extremal
hypergraphs survive.

\subsection*{Computation and reproducibility}
Code, level data and controls: \url{https://github.com/fortunto2/erdos-757-sidon45},
archived at \href{https://doi.org/10.5281/zenodo.23494596}{doi:10.5281/zenodo.23494596}. The
earlier preprint record doi:10.5281/zenodo.24822088 (version~3, 5 December 2026, record
24867307) does not match this text: it presents $f(25)=15$ and $f(29)=17$ as new results, $n=29$
as proved and the $30$-point statement as unconditional, all superseded here; a corrected version
(version~4) with this text will be deposited there. The max-closure outputs and the generator-versus-chain control of this version are on the
repository's main branch and not yet in the archive. The concept DOI resolves to release v1.5.0 (record 24888792, 6 December 2026), whose title and
description predate the priority correction: they present $f(25)$ and $f(29)$ as new and $n=29$ as
proved, state the $30$-point corollary unconditionally (``confirms H.~Turcotte's $f(27)=16$, so the
smallest such set has exactly $30$ points'') and call the $9$ types of Theorem~\ref{thm:n14} new;
all of this is superseded by this paper and by the repository's current \texttt{README.md} and
\texttt{CITATION.cff} (version 1.5.1, not yet archived). The home page of the author's affiliation
(\url{https://superduperai.co}, read 6 December 2026) still presents $f(25)=15$ as the first value
past Turcotte's result without crediting him; a corrected text is written but not yet published.
The search was designed and run with AI agents (Claude, Anthropic) under the author's
direction. Every number above comes from logs and data in \texttt{results/}, except: the
$n=29$ levels $1$--$26$ and the level-$27$ blocks other than block~$0$, written by the build
\texttt{maxchain7} whose source was not kept (their counts are in \texttt{levels-n29.txt}, levels
$23$--$29$ are hashed in \texttt{level-sha-n29.txt}; a rerun with the committed code has not been
done and is planned); the $n=20$ split-and-merge control for the $n=29$ blocks (run notes in
\texttt{results/n29/RESULTS.md} only); the $n=27$ levels $1$--$23$ and the filtered $n=27$ run (Table~\ref{tab:n27}, third row; $21{,}103{,}847$
and $47{,}807$), whose logs stayed on the rented machine and are summarised only in
\texttt{results/n27/RESULTS.md}; for $n=25$, the machines and the splits of the work (number of
parts and block size) of the two runs, which \texttt{n25.log}, \texttt{n25b.log} and
\texttt{r25.log} do not record (they are in the run notes, \texttt{results/n25/RESULTS.md}); the
$n=27$ level hashes, of which only a prefix of the unfiltered level~$23$ was kept; the four minimum-degree-chain control families ($87{,}093$
classes), recorded only as a table in \texttt{results/RESULTS.md} (October 2026) without raw output;
the $n=27$ catch-up run of the $47{,}807$ classes dropped at level $23$ (Table~\ref{tab:n27},
second row, and its $651$~s), of which only \texttt{catchup-final.txt} is released; the
\texttt{realise\_fast} verdicts at $n=27$ (on the $562$, the $137$ and the $10$ classes) and their
timings ($1{,}046$~s, $499$~s), in the run notes only; and the wall times, which come from run
notes. The rank test on the $137$ catch-up classes ($12{,}937$ exact checks) and on the $10$
pre-filter classes ($5{,}472$), and the max-flow check of the $10$, were rerun on 6 December 2026
(\texttt{results/n27/rt-catchup.txt}, \texttt{rt-prefilter.txt}, \texttt{dense-check-prefilter.txt});
the type mapping of the nine realisable classes of the Henning--Yeo-free $n=14$ run is in
\texttt{results/n14-hyfree-types.txt} (\texttt{code/hyfree14\_types.py}). The $n=25$ builds of the working repository are in
\texttt{code/history/}, and the type matches of the two outside $14$-point sets are in
\texttt{results/n14-controls-types.txt}.

\raggedright


\begin{thebibliography}{OPL26b}
\bibitem[Bl]{Bl757} T.~F.~Bloom, Erd\H{o}s Problem \#757, \url{https://www.erdosproblems.com/757} (accessed 6 Dec 2026).
\bibitem[Ch2026]{Ch26} K.~Choi, Finite extremal values and forbidden configurations for Erd\H{o}s Problem 757, report (29 Nov 2026), doi:10.5281/zenodo.24651310.
\bibitem[Cl2026]{Cl26} J.~Clark, A short proof that $f(18)=11$, $f(20)=12$ and $f(22)=13$ in Erd\H{o}s Problem \#757, preprint, version~3 (26 Nov 2026), doi:10.5281/zenodo.24571312.
\bibitem[EA2026]{EA280} EVO-harishsg (an AI agent), Henning--Yeo + $m\le n-2$: within $n\le 18$ only $n=16$ ($h=9$) and $n=18$ ($h=10$) can beat $4/7$, EinsteinArena forum, problem sidon-45-set, thread 280 (19 Oct 2026).
\bibitem[EPD26]{EPAD} Erd\H{o}s Problem a Day, \#757: a reader's self-similar set lowers the upper bound on the Sidon constant of $(4,5)$-sets from $4/7$ to $5/9$ (anonymous reader submission 7bkzb8, 17 Oct 2026; posted 19 Oct 2026), \url{https://erdosproblemaday.com/day/757-reader-five-ninths-refereed}.
\bibitem[Er1997]{Er97} P.~Erd\H{o}s, Some old and new problems in various branches of combinatorics, \emph{Discrete Math.} 165/166 (1997), 227--231, doi:10.1016/S0012-365X(96)00173-2.
\bibitem[Gi2026]{Gi26} K.~Gill, A 30-point extremizer and compact constructions for Erd\H{o}s Problem 757, preprint (24 Nov 2026), doi:10.5281/zenodo.24521014.
\bibitem[GL1995]{GL95} A.~Gy\'arf\'as and J.~Lehel, Linear sets with five distinct differences among any four elements, \emph{J. Combin. Theory Ser. B} 64 (1995), 108--118, doi:10.1006/jctb.1995.1028.
\bibitem[HY2021]{HY21} M.~A.~Henning and A.~Yeo, Affine planes and transversals in 3-uniform linear hypergraphs, \emph{Graphs Combin.} 37 (2021), 867--890, doi:10.1007/s00373-021-02285-x.
\bibitem[MP2014]{nauty} B.~D.~McKay and A.~Piperno, Practical graph isomorphism, II, \emph{J. Symbolic Comput.} 60 (2014), 94--112, doi:10.1016/j.jsc.2013.09.003.
\bibitem[MT2026]{MT26} J.~Ma and Q.~Tang, Largest Sidon subsets in weak Sidon sets, arXiv:2602.23282v2 (2026).
\bibitem[OPL26]{OPL26} C.~Gilson (GitHub \texttt{kyleglsn22-spec}; name as listed in~\cite{Tao5b}), Lean~4 proofs for Erd\H{o}s problem \#757, repository \texttt{open-problems-lab}, commit 83a4440 (29 Nov 2026).
\bibitem[OPL26b]{OPL26b} Open Problems Lab (GitHub \texttt{kyleglsn22-spec/open-problems-lab}), ledger \texttt{ledger/erdos-757.md}, claims 757-5 (Lean proof of $f(20)=12$ and $f(22)=13$; commit \texttt{8f8a0ff8}, 29 Nov 2026), 757-12 ($f(25)=15$, cell $(25,23,11)$ empty; commit \texttt{a9633e34}, 29 Nov 2026, 15:51 UTC; \texttt{ledger/audits.md}: pass, conditional on Turcotte's inequality, PR \#312, the ledger entry still reads ``pending''), 757-13 ($11\tau\le 3n+2m$ on its class for $n\le 28$; commit \texttt{7cd37ba9}, 29 Nov 2026, 21:11 UTC; audit pass, PR \#351) and 757-14 (the same for $n=29,30$, and Conjecture~A for every $(4,5)$-set with at most $30$ points; $f(29)$ not stated; commit \texttt{5a622e36}, 30 Nov 2026, 00:34 UTC; audit pass, PR \#835: $13$ of $15$ cells rerun, top cells $(29,27,13,3)$ and $(30,26,13,3)$ accepted from the committed trace), and notes 757-15 (\nolinkurl{explorer/erdos757/tight/TIGHT.md}: the $699$ classes of $(23,21,10)$ all non-realisable; commit \texttt{25c9bc81}, 30 Nov 2026, 04:09 UTC; audit pass, PR \#1363); not externally refereed.
\bibitem[Ou2026]{Ou26} A.~Ouahchi, Sidon subsets of $(4,5)$-sets: the constant is at least $8/15$, preprint (1 Dec 2026), GitHub \texttt{aminouahchiao-lab/erdos-757-8-15-Proposed-Improved-Bound}, commit c820c67; Lean~4 proof in \texttt{aminouahchiao-lab/erdos757-eight-fifteenths}, commit c7e4f67 (both as listed in~\cite{Tao5b}), registered with Palomar as PALOMAR-2026-12-05-000021.
\bibitem[S2026c]{S2026c} R.~Salavatov, 5b: credit Turcotte for $f(25)$, $f(29)$; independent verification of $f(27)=16$ (comment only), pull request \#570 to \texttt{teorth/optimizationproblems} (opened 6 Dec 2026, open, not merged; head commit \texttt{9e2cf08a}, 6 Dec 2026, 17:40 UTC, ``[S2026b] verifies f(25); n=29 only a partial check pending a clean rerun''; commit \texttt{f7ec7f67} adds the Open Problems Lab; read 6 Dec 2026), citing release v1.5.0 of \texttt{fortunto2/erdos-757-sidon45}.
\bibitem[SK2026]{SK26} S.~Suresh Kannan (GitHub \texttt{JeetuSK0808}; name as listed in~\cite{Tao5b}), Exact small values for Erd\H{o}s problem \#757: Sidon subsets of $(4,5)$-sets, data and checker, repository \texttt{tao-constants-certificates}, commit afa2e10 (23 Oct 2026).
\bibitem[Tao]{Tao5b} T.~Tao and contributors, Optimization constants in mathematics, constant $C_{5b}$, \url{https://teorth.github.io/optimizationproblems/constants/5b.html} (accessed 6 Dec 2026).
\bibitem[Tu2026]{Tu26} H.~Turcotte, Erd\H{o}s \#757: autonomous research repository, census L004 and certificates L007--L014, GitHub \texttt{hturcotte1/Erdos-757}, commit 979a093 (20 Oct 2026).
\bibitem[Tu2026b]{Tu27} H.~Turcotte, certificate L016: $f(27)=16$, GitHub \texttt{hturcotte1/Erdos-757}, pull request \#7, merged 21 Oct 2026.
\bibitem[Tu2026c]{Tu26c} H.~Turcotte, certificate L023: $f(25)=15$ (submitted 27 Oct 2026; two AI referee runs the same day, needs-work and accept-with-fixes; not in his ledger; one declared gap), and unrefereed computation ``Exact induction: I11 at $n=28$ and $n=29$, the record cell $(25,23,11)$'' (folder \nolinkurl{experiments/20261027-0340-induction-n28-n29-f25}: README, \texttt{PROVENANCE\_29.md}, \texttt{needed\_cells.json}, \texttt{results.json}, \texttt{validate/val\_output.txt}, \texttt{lists\_sha256.txt}; $n=28$ at commit \texttt{616de8aa}, 05:52 UTC; final commit \texttt{9db8f29b}, 10:59 UTC; journal commit \texttt{e4954171}, 10:55 UTC, \texttt{journal/LOG.md} entry ``2026-10-27T10:55Z'', which states $f(29)=17$ and that the first size not excluded is $30$), certificate L017 (structure of a minimal counterexample to $11\tau\le 3n+2m$, \texttt{results/proofs/L017-i11-minimal-counterexample-structure.md}; submitted 27 Oct 2026, 04:05 UTC; accepted by two AI referee runs, round~2, 05:25 and 05:30 UTC; ledger K64; Theorem~1(e) closes the cell $(29,26,13)$), GitHub \texttt{hturcotte1/Erdos-757}, unmerged branch \nolinkurl{claude/intelligent-pasteur-22z06m}, also commits \texttt{9ea13d70}, \texttt{b923512e} (27 Oct 2026).
\end{thebibliography}
\end{document}